\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Bubbles and the classifying spaces of free strict 2-categories},
  pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\St}{N_{\!\mathrm{St}}}
\newcommand{\ch}{C_*}
\newcommand{\calT}{\mathcal T}
\newcommand{\calA}{\mathcal A}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pol}{\mathrm{pol}}

\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\arr}{\Rightarrow}
\newcommand{\eps}{\varepsilon}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}: #1}}
\title{Bubbles and the classifying spaces\\ of free strict 2-categories}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A bubble is a nonidentity~$2$-cell from an identity arrow to itself. For a free strict~$2$-category, we prove that the canonical map from its presentation complex to its Street classifying space is a homotopy equivalence exactly when there are no bubbles. The same criterion governs the comparison from Street homology to polygraphic homology, proving Guetta's bubble-free conjecture. The presentation map is always~$3$-connected. A bubble gives a Hopf class of infinite order in its kernel on~$\pi_3$ and a copy of~$\Z$ as a direct summand in every positive even homology group of the classifying space.

We filter strings of rewrites by counting exchanges of adjacent steps. When there are no bubbles, the surviving chains correspond to cubes of simultaneous rewrites. Even with bubbles, the squares suffice to prove vanishing of third homology. A calculation on successive skeleta then gives a comparison theorem for every strict~$\omega$-category with weak local coefficients. The comparison is an isomorphism through degree three and a surjection in degree four.
\end{abstract}
{\fontsize{10.95pt}{11.8pt}\selectfont\tableofcontents}
\clearpage
\section{Introduction}

A presentation by objects, arrows and relations gives a two-dimensional CW complex. Keeping each relation as a directed~$2$-cell also gives a free strict~$2$-category. Its nerve records all pastings of these cells and can have nonzero homology in arbitrarily high degrees. The simplest example has one object, no generating arrows and one generating~$2$-cell on the identity arrow. The presentation complex is~$S^2$, whereas the classifying space is~$\mathbb{CP}^{\infty}$ up to homotopy~\cite[Example~4.10]{A}. When does the presentation complex give the full homotopy type?

\subsection{Main results}

Let~$P=(P_0,P_1,P_2)$ be a small~$2$-polygraph. The graph~$P_1\rightrightarrows P_0$ generates the paths, and each~$a\in P_2$ has specified parallel paths~$s(a),t(a)$ as source and target. We write~$a:s(a)\arr t(a)$ and concatenate paths in traversal order. Either path may be empty. Write~$1_x$ for the empty path at~$x$ and~$\id_u$ for the identity~$2$-cell of a path~$u$. Let~$C=P^*$ be the free strict~$2$-category. For any strict~$\omega$-category~$D$, put~$BD=|\St D|$, the realization of its Street nerve.

A \emph{bubble} in~$C$ is a~$2$-cell~$\alpha:1_x\arr1_x$ with~$\alpha\ne\id_{1_x}$. The condition concerns composites. For example, generators~$1_x\arr f$ and~$f\arr1_x$ form a bubble even if~$f$ is a nonempty loop. The presentation complex~$X_P$ has one cell per generator. Writing~$[w]_{\rm let}$ for the sum of the letters of~$w$ with multiplicity, its cellular complex is
\begin{equation}\label{eq:poly}
   L(P):\qquad 0\longrightarrow \Z P_2
    \xrightarrow{d_2}\Z P_1\xrightarrow{d_1}\Z P_0\longrightarrow 0,\qquad
   d_2 a=[t(a)]_{\rm let}-[s(a)]_{\rm let}\,,
\end{equation}
with~$d_1$ given by target minus source. Freeness identifies~$L(P)$ with the abelianization~$\lambda C$ computing polygraphic homology. The map~$j_P:X_P\to BC$ sends each relation disk to its Street triangle with composition triangles along its boundary (Section~\ref{sec:space}).

\begin{theorem}\label{thm:main}
For every small~$2$-polygraph~$P$, the map~$j_P$ is~$3$-connected. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $C=P^*$ is bubble-free.
\item The canonical comparison~$\pi_C:\ch(\St C)\to L(P)$ is a quasi-isomorphism.
\item $H_4(BC;\Q)=0$.
\item $j_P$ is a homotopy equivalence.
\item $j_P$ is injective on~$\pi_3$ at every vertex.
\end{enumerate}
\end{theorem}

The equivalence of~\textup{(i)} and~\textup{(ii)} proves Guetta's Conjecture~6.6.5~\cite{G}. Theorem~\ref{thm:bubbles} gives lower bounds on the ranks of~$\ker\pi_3(j_P)$ and~$H_{2r}(BC;\Z)$ for~$r\ge1$ in terms of independent bubble count vectors at one object.

For general strict~$\omega$-categories, Guetta proved the comparison in degrees zero and one, gave counterexamples in each degree at least four and asked about degrees two and three~\cite[Proposition~4.6.23 and paragraph~4.6.24]{G}. Both admit a positive answer, even for the weak local systems of Guetta and Maltsiniotis~\cite{GM} (Section~\ref{sec:coeff}).

\begin{theorem}\label{cor:omega}
For every small strict~$\omega$-category~$E$ and every weak local system~$M$ on~$E$, the canonical comparison~$H_k(\St E;M)\to H_k^{\pol}(E;M)$ is an isomorphism for~$0\le k\le3$ and a surjection for~$k=4$. If~$E$ is free on a~$2$-polygraph and has no bubbles, it is an isomorphism in every degree.
\end{theorem}

The range of isomorphisms is sharp even for constant coefficients. In the opening example the comparison in degree four is~$\Z\to0$.

\subsection{How exchanges enter the proof}

Consider two rewrites on disjoint parts of a path. Applying them in either order gives the same~$2$-cell by interchange. The two schedules are the two triangles of a square. For~$m$ simultaneous rewrites there are~$m!$ schedules, and the corresponding cube gives their alternating shuffle. The difficulty is to recognize these cubes among all simplices in a hom-category. With empty inputs or outputs, even the same two boxes may exchange twice in succession.

In Proposition~\ref{lem:normal} we show that bubble-freeness is equivalent to termination of right exchanges on all executions. In that case the height of a list counts the exchanges needed to reach normal form. A simplex in the nerve of a hom-category can then be recorded by a list with cuts separating normal blocks. At fixed height a cut can be removed freely unless it separates a pair admitting a right exchange. Inserting a free cut contracts that part of the complex. The surviving executions require a cut at every gap. They are exactly the right-to-left schedules of cubes. This proves a local homotopy equivalence in Section~\ref{sec:vertical}.

The horizontal bar construction of Section~\ref{sec:bar} admits a second cut calculation. This time all cuts are free, and the only surviving words have a single letter. Even in the presence of bubbles, the square relations control enough of the local homology to imply~$H_3(BC;\Z)=0$. Section~\ref{sec:low} uses this vanishing to compare successive skeleta of a free resolution. Section~\ref{sec:space} applies the comparison on universal covers and identifies the obstruction on~$\pi_3$.

Throughout, categories are small and free generation is in the sense of polygraphs. Simplicial chains are normalized with integral coefficients unless otherwise stated. No finiteness hypothesis or termination assumption on rewriting paths by~$P_2$ is imposed.

\section{Exchanges of elementary rewrites}\label{sec:exchange}

A morphism in the ordinary category~$C(x,y)$ records a way of rewriting one path into another. A list of elementary rewrites remembers more information. It specifies the order in which disjoint parts of the path were changed. We first determine when this extra information can be removed by oriented exchanges.

\subsection{Executions and right exchanges}

An elementary step is a contextual occurrence
\begin{equation*}
     l\,s(a)\,r \longrightarrow l\,t(a)\,r \qquad (a\in P_2)\,.
\end{equation*}
An \emph{execution} consists of an initial path and a finite composable list of steps. On the current path,~$(h,a)$ with~$h=|l|$ specifies the occurrence even for empty~$s(a)$. Put
\begin{equation*}
    i(a)=|s(a)|,\qquad o(a)=|t(a)|,\qquad \delta(a)=o(a)-i(a)\,.
\end{equation*}
A gap of a path has an object label. An occurrence with empty input must have this object as both endpoints.

Two adjacent steps acting on juxtaposed factors can be performed in either order. The quotient of executions by these exchanges is precisely~$C(x,y)$. Indeed, concatenate lists for vertical composition. For horizontal composition, execute the left list and then the right list in their respective contexts. Exchanges allow any interleaving of the two lists preserving the order within each. This proves interchange, and the prescribed concatenations are strictly associative and unital. Evaluation in any strict~$2$-category respects the exchanges and is uniquely determined by the generator images. This gives the universal property of~$P^*$. In particular, the number of occurrences of each generator is well defined. A morphism has length zero exactly when it is an identity.

Write the steps in time order. The \emph{right exchange} of Delpeuch and Vicary~\cite[Definitions~1.13--1.14]{DV} takes the form
\begin{equation}\label{eq:rightmove}
    (h,a)(k,b)\ \longrightarrow_R\ (k,b)(h+\delta(b),a)
                  \qquad\text{if }h\ge k+i(b)\,.
\end{equation}
The input to~$b$ lies in the unchanged prefix to the left of~$a$. Equality allows adjacent intervals, including an empty interval at their common endpoint. Forgetting the orientation of~\eqref{eq:rightmove} recovers all exchanges. We count a move even when its two lists coincide, as happens for two copies of a generator~$1_x\arr1_x$. An execution is \emph{normal} if it admits no right exchange.

\begin{example}\label{ex:cup}
Let~$f,g$ be distinct loops at one object, with rules~$d:f\arr 1$ and~$b:1\arr g$. A nonempty execution out of~$1$ creates a~$g$ that can never disappear. Thus there are no bubbles. Yet the same two boxes can be exchanged twice in succession. Starting at~$f$, one has
\begin{equation*}
    (1,b)(0,d)\ \longrightarrow_R\ (0,d)(0,b)
               \ \longrightarrow_R\ (0,b)(1,d)\,.
\end{equation*}
In the middle execution the path between the steps is empty. The insertion can now be placed on the other side of the deletion.
\end{example}

\subsection{A bound on the number of exchanges}

Delpeuch and Vicary proved termination for boundary-connected diagrams and obtained a cubic bound~\cite[Corollary~2.16 and Theorem~3.4]{DV}. We give a counting proof adapted to typed executions. It also gives a grading for the filtration in Section~\ref{sec:vertical}.

\begin{proposition}\label{lem:normal}
Right exchange terminates on all executions of~$P$ if and only if~$P^*$ is bubble-free. In that case every morphism has a unique normal execution. All reductions of an execution~$w$ of length~$m$ to normal form have the same length~$H(w)$, and
\begin{equation}\label{eq:height}
       H(w)\le m(m-1)^2,\qquad
       w\longrightarrow_R w'\ \Longrightarrow\ H(w')=H(w)-1\,.
\end{equation}
\end{proposition}

\begin{proof}
Suppose first that an execution~$B$ of positive length~$m$ represents a bubble. Juxtapose two copies and execute the right copy first. Move each step of the left copy, in order, past all steps of the right copy. These are~$m^2$ right exchanges. Since both the input and the output of each copy are empty, the initial and final lists are both~$BB$. This is a nonempty directed cycle.

Now assume bubble-freeness. Draw an execution with time increasing upwards, one box per step and one wire per path letter. Every box is connected by wires to the bottom or top boundary, ignoring orientation. Indeed, if a component containing a box missed both boundaries, take a small closed regular neighbourhood of that component disjoint from the other components and fill its bounded holes. Its outer boundary is a simple closed curve in a single region of the diagram. Keep everything inside, including any nested components. Give the entire exterior the object label of that region. Even when a horizontal line meets the interior in several intervals, all the intervening gaps now carry this same label. The retained wires are still progressive, so slicing at the retained box heights gives a positive-length execution from an empty path to itself. This contradicts bubble-freeness.

Temporarily distinguish the~$m$ boxes. Name each wire by its position on the input boundary or by the box and output port where it begins. Carry these labels through the exchanges, which preserve the incidence of every wire with its ports. For each unordered pair choose an ordering~$(v,w)$ and a simple undirected path~$\gamma$ from a boundary to~$v$ avoiding~$w$. Choose~$v$ nearest to a boundary among the pair. A shortest path to~$v$ cannot pass through~$w$. The path has at most~$m-1$ wires. Give each wire~$e$ a number~$\sigma_e$ equal to~$1$ or~$-1$ according as~$\gamma$ traverses it with or against time, and zero off~$\gamma$.

At the step~$w$, sum these numbers over the wires in the right and left contexts of~$w$ and take the difference
\begin{equation*}
      I_{v,w}=\sum_{e\ \mathrm{right\ of}\ w}\sigma_e
                        -\sum_{e\ \mathrm{left\ of}\ w}\sigma_e\,.
\end{equation*}
An exchange missing~$w$ leaves this slice unchanged. If an earlier box~$u$ on the right passes~$w$, the outputs of~$u$ in the right context are replaced by its inputs. If~$w$ passes a later box~$u$ on the left, the inputs of~$u$ in the left context are replaced by its outputs. In either case the increment is
\begin{equation*}
    \sum_{e\in\mathrm{in}(u)}\sigma_e-\sum_{e\in\mathrm{out}(u)}\sigma_e
       =\begin{cases}1 & u=v\,,\\ 0 & u\ne v\,.\end{cases}
\end{equation*}
This is the net flow into~$u$ along~$\gamma$. With these paths fixed throughout a reduction, the sum of~$I_{v,w}$ over all pairs increases by exactly one per exchange. For~$m\ge 1$ its absolute value is at most~$(m-1)\binom m2$. This gives the bound in~\eqref{eq:height}, also immediate for~$m=0$.

Disjoint exchanges commute. For an overlap of three steps the two inequalities
\begin{equation*}
   h_1\ge h_2+i(a_2),\qquad h_2\ge h_3+i(a_3)
\end{equation*}
place the three occurrences side by side, executed from right to left. Write~$\delta_j=\delta(a_j)$. Either first exchange extends by two more to
\begin{equation*}
    (h_3,a_3)(h_2+\delta_3,a_2)(h_1+\delta_2+\delta_3,a_1)\,.
\end{equation*}
Indeed,~$h_1+\delta_2\ge h_2+o(a_2)\ge h_3+i(a_3)$ permits the middle exchange after swapping the first pair. In the other order the last exchange uses~$h_1+\delta_3\ge h_2+\delta_3+i(a_2)$. This braid calculation~\cite[Lemma~4.1]{DV} includes shared gaps and empty inputs or outputs.

Termination and these local diamonds give a unique normal form. They also give equal lengths by induction on the maximum remaining number of moves. Two different first moves admit continuations of equal length to a common execution, and the induction hypothesis applies after either first move. This proves~\eqref{eq:height}.
\end{proof}

\subsection{Simultaneous rewrites}

A \emph{horizontal word} is a composable word in~$P_1$ and~$P_2$, where a~$2$-generator has the endpoints of its source. Its degree is the number of~$2$-letters. For degree~$m>0$ write
\begin{equation}\label{eq:row}
       U=u_m a_m u_{m-1}a_{m-1}\cdots u_1a_1u_0
\end{equation}
with each~$u_j$ a possibly empty path. Begin with all~$a_j$ replaced by~$s(a_j)$. A schedule changes these factors to~$t(a_j)$ in any prescribed order. Write~$\rho(U)$ for the right-to-left schedule~$a_1,\ldots,a_m$.

\begin{lemma}\label{lem:row}
For~$m>0$, the map~$U\mapsto\rho(U)$ is a bijection from words~\eqref{eq:row} to executions of length~$m$ admitting a right exchange at every adjacent position. If~$P^*$ is bubble-free, every other schedule of~$U$ has strictly smaller height.
\end{lemma}

\begin{proof}
Let~$u$ be the initial path and~$(h_j,a_j)$ the successive steps of an execution with~$h_j\ge h_{j+1}+i(a_{j+1})$ for~$j<m$. The prefix of length~$h_j$ is untouched through step~$j$. Thus the input of each later step lies in the original path to the left of the earlier inputs. The intervening subpaths of~$u$ are determined by
\begin{equation}\label{eq:gaps}
 \begin{aligned}
  |u_m|&=h_m, & |u_0|&=|u|-h_1-i(a_1)\,,\\
  |u_j|&=h_j-h_{j+1}-i(a_{j+1}) && (1\le j<m)\,.
 \end{aligned}
\end{equation}
At a common gap, place the zero-input occurrences in reverse execution order. This recovers~$U$, and~\eqref{eq:gaps} gives the prescribed offsets for~$\rho(U)$.

To obtain any schedule, move its desired first occurrence to the front, then its desired second occurrence into the second place, and continue. The unchosen occurrences stay in right-to-left order. Each swap is a right exchange in the current contexts. A nonidentity permutation of the occurrences therefore lowers height strictly by~\eqref{eq:height}, even when labels repeat.
\end{proof}

\section{Cubes in the hom-categories}\label{sec:vertical}

The different schedules of a horizontal word triangulate a single cube. We compare these cubes with the nerve of the hom-category in two stages. The squares account for all relations among elementary steps, whether or not there are bubbles. The higher cubes account for the entire homotopy type in the bubble-free case.

\subsection{The cubical map}

For~$x,y\in P_0$ let~$K(x,y)$ have one cube~$[0,1]^m$ for each degree-$m$ horizontal word from~$x$ to~$y$. Order its coordinates from left to right. Setting a coordinate to~$0$ or~$1$ replaces the corresponding~$2$-letter by its source or target path. The prescriptions commute on distinct coordinates and define a cubical CW complex, with possible boundary identifications. The vertices of each cube give a functor~$[1]^m\to C(x,y)$ by interchange. Triangulating in the coordinate order gives a cellular map
\begin{equation}\label{eq:k}
      k_{x,y}: K(x,y)\longrightarrow |N C(x,y)|\,,
\end{equation}
where~$N$ is the ordinary nerve.

Assemble the cellular chains into the free graded category~$\calT$ over~$\Z$ on~$P_1$ in degree zero and~$P_2$ in degree one, with object set~$P_0$. Concatenation is the product. The cubical differential is the derivation given by
\begin{equation}\label{eq:dT}
         d(e)=0,\qquad d(a)=t(a)-s(a)\,.
\end{equation}
Here a path is a single basis element of degree zero, including the unit if the path is empty. In particular~\eqref{eq:dT} differs from the letter sum in~\eqref{eq:poly}.

Put~$\calA(x,y)=\ch(NC(x,y))$. The Eilenberg--Zilber shuffle followed by horizontal composition makes~$\calA$ a differential graded category. Its product is associative and unital by the corresponding identities for shuffles. Both categories are augmented by sending every path to~$1$ and positive degrees to zero, with a copy of~$\Z$ in each hom of the target. The maps~\eqref{eq:k} induce the augmented differential graded functor
\begin{equation}\label{eq:phi}
       \Phi:\calT\longrightarrow\calA,\qquad
       e\longmapsto [e],\qquad a\longmapsto [a]\,.
\end{equation}
Indeed, the boundary of the edge~$[a]$ is~$[t(a)]-[s(a)]$. On a word with~$m$ boxes the shuffle is the sum over their~$m!$ schedules, each with its permutation sign and one step in each simplicial slot. These are the oriented top simplices in the triangulation.

\begin{proposition}\label{prop:two}
For every~$P$, the map~$k_{x,y}$ induces an isomorphism of fundamental groupoids on the vertices. The map~$\Phi_{x,y}$ induces isomorphisms on~$H_0,H_1$ and a surjection on~$H_2$.
\end{proposition}

\begin{proof}
The edges of~$K(x,y)$ are the elementary steps and its squares impose precisely the exchanges. This presents the groupoid completion of~$C(x,y)$, which is the fundamental groupoid of its nerve on the vertices. This proves the first assertion and those about~$H_0,H_1$.

Write~$D=C(x,y)$ and work in~$C_2(ND)/\partial C_3(ND)$. For an execution~$E$ with composite~$\bar E$, define a fan~$F(E)$ by starting at zero and adjoining each successive step~$a$ by the rule~$F(Ea)=F(E)+[\bar E\mid a]$. Degenerate terms are zero. Modulo boundaries we have
\begin{equation*}
  [g\mid h]-[fg\mid h]+[f\mid gh]-[f\mid g]=0
\end{equation*}
with composites in traversal order. Taking~$f=\bar E$, $g=\bar E'$ and adjoining a last step~$h$ to~$E'$ gives by induction
\begin{equation}\label{eq:fan}
        F(EE')=F(E)+F(E')+[\bar E\mid\bar E']\,.
\end{equation}
An exchange inside~$E$ therefore changes~$F(E)$ by the signed difference of the two triangles of its square. The common prefix and suffix cancel by~\eqref{eq:fan}.

Choose an execution~$E_f$ for every arrow~$f$, empty for identities. Modulo the image of~$\Phi_2$ we may replace~$F(E_f E_g)$ by~$F(E_{fg})$ because the two executions represent the same arrow. Thus
\begin{equation*}
         [f\mid g]\equiv F(E_{fg})-F(E_f)-F(E_g)\,.
\end{equation*}
On a~$2$-cycle the right sides sum to zero, since they are minus the linear extension of~$f\mapsto F(E_f)$ applied to its boundary. Thus each~$2$-cycle~$z$ has the form~$z=\Phi_2(c)+\partial q$ for a cubical~$2$-chain~$c$ and a simplicial~$3$-chain~$q$. Taking boundaries gives~$\Phi_1(dc)=0$. Executions of length one admit no exchange, so~$\Phi_1$ is injective and~$dc=0$.
\end{proof}

\subsection{The filtration by cuts}

\begin{theorem}\label{prop:vertical}
If~$C$ is bubble-free, every~$k_{x,y}$ is a homotopy equivalence. In this case~$\Phi_{x,y}$ in~\eqref{eq:phi} is a degreewise split injection with contractible quotient. Conversely, if there is a bubble at~$x$, the kernel of~$H_r(\Phi_{x,x})$ contains an element of infinite order for each~$r\ge 2$.
\end{theorem}

\begin{proof}
Assume bubble-freeness and fix~$x,y$. A basis simplex~$[\gamma_1\mid\cdots\mid\gamma_q]$ in positive degree consists of nonidentity composable arrows. Represent each by its unique normal execution and concatenate the blocks without reducing across their cuts. Let~$w$ be the resulting execution,~$m$ its length and~$S\subseteq\{1,\ldots,m-1\}$ its set of cuts. Filter by the lexicographically ordered pair~$(m,H(w))$, taking the span of terms up to each pair. Give a horizontal word~$U$ of degree~$m$ the index~$(m,H(\rho(U)))$. Paths have index~$(0,0)$ on both sides.

An outer face drops a nonempty block and lowers~$m$. An inner face merges two blocks. If their concatenation is normal, only the cut is lost. Otherwise normalization uses at least one right exchange, legal also in the full execution, so the height drops. On~$\calT$ every boundary term lowers~$m$. By Lemma~\ref{lem:row}, the unique term of highest index in~$\Phi(U)$ is the fully cut~$\rho(U)$ with coefficient~$(-1)^{m(m-1)/2}$. In degree zero the map is the identity.

\paragraph{Required and optional cuts.}
For fixed~$w$ of positive length let~$R(w)$ be the set of positions admitting a right exchange. An interval is normal exactly when it contains no such adjacent pair. Hence the cut sets giving normal blocks are exactly~$S\supseteq R(w)$. In the associated graded, the summand for~$w$ has a basis~$e_S$ in degree~$1+|S|$ and differential
\begin{equation}\label{eq:cuts}
  d e_S=\sum_{s\in S\setminus R(w)}(-1)^{\nu(s,S)} e_{S\setminus\{s\}},
  \qquad \nu(s,S)=1+|\{t\in S:t<s\}|\,.
\end{equation}
The exponent is the index of the inner face counted from the left. Removing a required cut lowers the filtration and gives no term in~\eqref{eq:cuts}.

If some gap~$c$ is optional, insertion at that gap defines a contraction
\begin{equation}\label{eq:insert}
    h(e_S)=\begin{cases}
      (-1)^{\nu(c,S)}e_{S\cup\{c\}} & c\notin S\,,\\
      0 & c\in S\,.
    \end{cases}
\end{equation}
The terms involving distinct gaps in~$dh+hd$ cancel in pairs, and insertion and deletion at~$c$ contribute~$+1$. If every gap is required, the sole basis element is the fully cut word in degree~$m$. By Lemma~\ref{lem:row} these last basis elements are exactly the leading terms of the shuffles. For example, the first two lists in Example~\ref{ex:cup} are the leading terms for~$db$ and~$bd$. Their composites agree, but the fully cut simplices are distinct.

\paragraph{A contraction before passage to the graded complex.}
Replace the fully cut~$\rho(U)$ by~$(-1)^{m(m-1)/2}\Phi(U)$. This triangular change of basis has diagonal entries one. Its off-diagonal part strictly lowers the index, and each index has only finitely many predecessors in the range~$0\le H\le m(m-1)^2$ of~\eqref{eq:height}. The change of basis is therefore invertible, even for infinite~$P$. Thus~$\Phi$ is a split injection of graded groups. In the quotient the remaining basis consists of the words with an optional gap, with their admissible cuts. Define~$h$ on this basis by~\eqref{eq:insert} at the first optional gap. For the actual quotient differential,~$L=dh+hd-1$ strictly lowers the filtration by~\eqref{eq:cuts}. The identity~$d^2=0$ gives~$dL=Ld$. Hence the corrected operator
\begin{equation}\label{eq:correct}
      \widehat h=h(1+L)^{-1}=h\sum_{j\ge0}(-L)^j
\end{equation}
is a finite sum on each chain and satisfies
\begin{equation*}
      d\widehat h+\widehat h d=(dh+hd)(1+L)^{-1}=1\,.
\end{equation*}

One can see the correction already in three deletions. In Example~\ref{ex:cup} delete the leftmost~$f$ three times, starting from~$fff$, and denote the steps in order by~$p,q,r$. All cuts are optional. In the quotient the single steps vanish, and
\begin{equation*}
  h[pqr]=-[p\mid qr],\qquad dh[pqr]=[pqr]-[qr]\,.
\end{equation*}
The term~$[qr]$ comes from an outer face. Formula~\eqref{eq:correct} gives~$\widehat h[pqr]=-[p\mid qr]-[q\mid r]$, whose boundary is~$[pqr]$.

The filtration argument works with any local system of abelian groups on~$|NC(x,y)|$. Use the pullback system on~$K(x,y)$ and the coefficient group of the initial vertex of a cube or simplex. Every top simplex of a triangulated cube starts at that same vertex. The only simplicial face requiring transport is the first outer face, which lowers~$m$. Cubical faces also lower~$m$. At a fixed execution the maps in~\eqref{eq:cuts} and the leading terms of the shuffles are signed identities on the same group. The triangular transformation of direct summands and the contraction still apply. By Proposition~\ref{prop:two}, on each component the pullback of the universal cover is universal. Taking the free abelian groups on its fibres gives a homology isomorphism on the covers. The homological Whitehead theorem on each simply connected cover and Whitehead's theorem downstairs prove the assertion about~$k_{x,y}$.

\paragraph{The obstruction in a hom-category.}
Let~$B$ be a bubble of length~$m>0$ at~$x$. Sum the degree-one words~$l a r$ of its successive steps to obtain~$z\in\calT(x,x)_1$. Equation~\eqref{eq:dT} telescopes to~$dz=0$. Collapse all objects to one, send every edge to~$1$ and every~$2$-generator to~$t$ in the free associative graded algebra~$\Z\langle t\rangle$ with~$|t|=1$ and zero differential. This is a chain map and sends~$z^r$ to~$m^rt^r$. Thus each~$[z^r]$ has infinite order.

In the nerve, the composition triangles identify~$\Phi z$ in homology with the single edge~$[B]$. Both endpoints are the unit path, so its shuffle square is~$[B\mid B]-[B\mid B]=0$. Multiplicativity gives~$H_r(\Phi)[z^r]=0$ for all~$r\ge2$.
\end{proof}

\begin{example}\label{ex:james}
Suppose all sources and targets are nonempty. Empty paths are isolated in~$\coprod_{x,y} K(x,y)$. On nonempty paths we recover the Squier complex~\cite[Definition~3.1]{GS} by taking the generators as negative faces and adjoining formal inverses. Its components are aspherical by Farley's theorem~\cite[Theorem~8.5]{GS}. Empty inputs can change this conclusion even without bubbles. Take one vertex, one loop~$e$ and two rules~$a,b:1\arr e$. Every step increases length. Form a circle from two arcs~$a,b$ with common endpoints~$1,e$, based at~$1$. The cells of the James reduced product~$J(S^1)$ are words in~$e,a,b$, with the basepoint deleted. Its product cells have precisely the face maps of~$K(*,*)$, and both spaces have the weak topology for these cells. Thus
\begin{equation*}
          |NC(*,*)|\simeq J(S^1)\simeq\Omega S^2
\end{equation*}
by Theorem~\ref{prop:vertical} and the James reduced product theorem~\cite{J}. Here the James map is a weak equivalence and~$\Omega S^2$ has CW type~\cite[Section~4.J, Theorem~4J.1]{H}. Thus the hom-space has~$\pi_2\cong\Z$, while~$X_P$ consists of two disks glued along~$e$ and is homeomorphic to~$S^2$.
\end{example}

\paragraph{Two finite examples.}
For one object with loops~$a,b$ let~$\eps$ denote the empty path. System~I has the rules~$\eps\arr b$ and~$a\arr\eps$ of Example~\ref{ex:cup}. System~II adds
\begin{equation*}
   b\arr ba,\quad ab\arr b,\quad ba\arr ab,\quad a\arr a,\quad
   \eps\arr bb,\quad aa\arr\eps\,.
\end{equation*}
Both systems are bubble-free. A first step from~$\eps$ creates a~$b$, and its count never decreases. Yet~$a\arr a$ in system~II can be iterated indefinitely.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
 & I & II\\
\midrule
Maximum initial path length & 3 & 2\\
Maximum number of steps & 5 & 4\\
\midrule
Positive-length executions & 132,619 & 215,469\\
Right exchanges & 260,710 & 253,424\\
Exchanges repeatable at the same position & 10,903 & 4,499\\
Maximum height & 16 & 10\\
Positive-degree horizontal words & 2,505 & 3,591\\
Signed shuffle terms & 160,050 & 65,442\\
\bottomrule
\end{tabular}
\end{center}

The accompanying script \texttt{check\_bubble.py} enumerates all executions within the two input bounds, without bounding intermediate path lengths. It checks confluence, the unit drop in height, the bijection of Lemma~\ref{lem:row}, the leading terms and the signed chain identity. For the latter it compares merged pairs by undirected exchange search independently of the computed normal forms. It also checks the two parallel rules of Example~\ref{ex:james} on the empty input through two steps. The contraction test uses the associated graded differential~\eqref{eq:cuts} and insertion~\eqref{eq:insert} for all sets of required gaps on up to five occurrences. The correction in~\eqref{eq:correct} is proved algebraically above.

\section{From hom-categories to the classifying space}\label{sec:bar}

In a hom-category, a relation between schedules contributes in simplicial degree two. In the classifying space, the same calculation occurs one degree higher because a hom-category occupies at least one horizontal slot. This shift will give the vanishing of~$H_3(BC)$ without any restriction on bubbles.

\subsection{The horizontal bar construction}

For an augmented differential graded category~$\mathcal D$ on~$P_0$ as above, form the simplicial chain complex
\begin{equation*}
 B_p(\mathcal D)=
 \bigoplus_{x_0,\ldots,x_p}
 \mathcal D(x_0,x_1)\otimes\cdots\otimes\mathcal D(x_{p-1},x_p),
 \qquad B_0(\mathcal D)=\Z P_0\,,
\end{equation*}
where the tensor formula is for~$p>0$. The inner faces compose, the outer faces apply the augmentations and degeneracies insert units. Write~$\overline B$ for horizontal normalization. In horizontal degree~$p$ the total differential is~$d_h+(-1)^p d_v$, with~$d_v$ the tensor differential.

\begin{lemma}\label{lem:nerve}
There is a natural zigzag of quasi-isomorphisms
\begin{equation*}
        \ch(\St C)\simeq\Tot\overline B(\calA)\,.
\end{equation*}
The map~$\Tot\overline B(\Phi)$ induces isomorphisms through degree two and a surjection in degree three. It is a quasi-isomorphism when~$C$ is bubble-free.
\end{lemma}

\begin{proof}
Consider the bisimplicial nerve
\begin{equation*}
    Y_{p,q}=\coprod_{x_0,\ldots,x_p}\prod_{j=1}^{p}
                  N_q C(x_{j-1},x_j)\,.
\end{equation*}
The diagonal is naturally weakly equivalent to~$\St C$ by Ara and Maltsiniotis~\cite[Theorem~3.16]{AM}. The bisimplicial Eilenberg--Zilber theorem~\cite[Section~8.5]{W} compares diagonal chains with the normalized total complex. In each horizontal degree the iterated shuffle
\begin{equation*}
           B_p(\calA)\longrightarrow \ch(Y_{p,\bullet})
\end{equation*}
is a quasi-isomorphism by Eilenberg--Zilber. Naturality, associativity and the unit law give compatibility with the horizontal operators. For an outer face use naturality for the map of the omitted factor to a point. These comparisons pass to total complexes by the first-quadrant column filtration. One can work throughout with unnormalized horizontal chains and then divide out degeneracies, which are acyclic in each row.

Use the homological cone, so that~$\Cone(f)_q=Y_q\oplus X_{q-1}$ for~$f:X\to Y$. By Proposition~\ref{prop:two} the cone of each hom map of~$\Phi$ is acyclic through degree two. Tensoring with a nonnegative complex of free groups preserves this vanishing, by filtering the tensor product by the degree in the free factor. Replacing the factors one at a time and taking direct sums gives the same vanishing for~$\Cone(B_p(\Phi))$. For~$p=0$ the map is the identity.

Filter the cone before horizontal normalization by horizontal degree. In column~$p$, multiplying the shifted source component by~$(-1)^p$ identifies the vertical differential with~$(-1)^p$ times the usual cone differential. Thus
\begin{equation*}
 E^1_{p,q}=H_q\bigl(\Cone(B_p(\Phi))\bigr)
       \ \Longrightarrow\ H_{p+q}\bigl(\Cone(\Tot B(\Phi))\bigr)\,.
\end{equation*}
A nonzero entry on the first page requires~$p\ge1$ and~$q\ge3$. The total cone has zero homology through degree three. If~$C$ is bubble-free, Theorem~\ref{prop:vertical} gives acyclicity in every column. Horizontal normalization preserves both conclusions.
\end{proof}

\subsection{A three-term model}

The horizontal calculation requires only freeness of the graded category~$\calT$. A path~$w=e_1\cdots e_k$ determines a chain
\begin{equation*}
     F_B(w)=\sum_{j=2}^k [e_1\cdots e_{j-1}\mid e_j]
           \ \in \overline B_2(\calT)_0\,.
\end{equation*}
The sum is zero for paths of length at most one. The bar boundary telescopes to~$\sum_j[e_j]-[w]$, with the unit bar entry interpreted as zero.

\begin{proposition}\label{prop:bar}
For every~$P$ there is a quasi-isomorphism~$J:L(P)\to\Tot\overline B(\calT)$ given on generators by
\begin{equation}\label{eq:barsection}
       J(x)=x,\qquad J(e)=[e],\qquad
       J(a)=-[a]+F_B(t(a))-F_B(s(a))\,.
\end{equation}
\end{proposition}

\begin{proof}
On a single entry~$[a]$ the vertical differential has sign~$-1$ and the two outer faces vanish. Thus~$d(-[a])=[t(a)]-[s(a)]$. The fan boundaries turn this difference into the required letter sums, proving the chain identity.

Give the objects weight zero, each edge weight one and each~$2$-generator~$a$ weight
\begin{equation*}
           1+\max\{|s(a)|,|t(a)|\}\,.
\end{equation*}
Add weights under concatenation and across bar entries, and filter both sides by total weight. In the normalized bar complex each entry is a nonempty horizontal word. The internal differential strictly lowers weight, including when it increases word length. Every nonzero outer face also lowers weight. On~$L(P)$ the differential strictly lowers weight, as do the two correction terms of~\eqref{eq:barsection} relative to~$a$.

In the associated graded, only inner merges remain. For a fixed concatenation of length~$\ell>0$ every cut set is allowed, giving~\eqref{eq:cuts} with no required gaps and the constant additional degree of the~$2$-letters. When~$\ell\ge2$, contract at the first gap by~\eqref{eq:insert}. Length one leaves the individual letters, and weight zero leaves the objects. The graded map selects precisely these classes, with sign~$-1$ on~$2$-letters. Induction on weight by the long exact sequences of successive filtration stages gives the quasi-isomorphism at each finite stage. The union computes homology since filtered colimits of abelian groups are exact.
\end{proof}

\begin{corollary}\label{prop:higher}
Every free strict~$2$-category~$C$ satisfies~$H_3(BC;\Z)=0$. If~$C$ is bubble-free, then~$H_n(BC;\Z)=0$ for every~$n>2$.
\end{corollary}
\begin{proof}
The source of~$\Tot\overline B(\Phi)$ has no homology above degree two by Proposition~\ref{prop:bar}. Apply Lemma~\ref{lem:nerve}.
\end{proof}

The bar calculation gives the needed vanishing. To identify the canonical comparison in the remaining degrees, we compute what the map on Street chains does when a new dimension of cells is added.

\section{The canonical comparison}\label{sec:low}

For a strict~$\omega$-category~$D$, let~$D^{(n)}$ retain its cells through dimension~$n$ and only identities above it. No relations from higher cells are imposed. Write~$S(D)=\ch(\St D)$. The abelianization~$\lambda_nD$ is generated by~$n$-cells modulo additivity for each composition of~$n$-cells. Identities in positive dimensions have class zero, and the differential is target minus source. For free~$D$ the classes of the generating cells form a basis.

The counit of Street categorification induces a natural chain map
\begin{equation}\label{eq:canonical}
       \pi_D:S(D)\longrightarrow \lambda D\,.
\end{equation}
It sends a simplex~$\sigma:\mathcal O_k\to D$ to the class of the image of the principal~$k$-cell of the oriental~$\mathcal O_k$. The alternating face formula for the oriental gives the chain identity. For free~$D$, this map represents the canonical comparison with polygraphic homology~\cite[Remark~4.5.6]{G}. For general~$D$ we will apply it to a free resolution.

\subsection{Relative homology of successive skeleta}

\begin{lemma}\label{lem:layer}
Let~$D$ be a strict~$\omega$-category and~$n\ge1$. The pair~$(BD^{(n)},BD^{(n-1)})$ has zero relative homology below degree~$n$. In degree~$n$, the map induced by~\eqref{eq:canonical} is an isomorphism
\begin{equation}\label{eq:layer}
     H_n(BD^{(n)},BD^{(n-1)};\Z)
      \xrightarrow{\ \sim\ }\lambda_nD\,.
\end{equation}
\end{lemma}

\begin{proof}
Set~$E=D^{(n)}$ and~$F=D^{(n-1)}$. The quotient~$\lambda E/\lambda F$ is~$\lambda_nD$ in degree~$n$ and zero elsewhere. We first compute the relative group independently of~$\pi$ and then identify the map by naturality.

Use the iterated nerve of strict~$n$-categories~\cite[Section~3]{AM} for both~$E$ and~$F$. Recursively its value on~$(p_1,\ldots,p_n)$ is
\begin{equation*}
  N^{(n)}_{\boldsymbol p}E=
  \coprod_{x_0,\ldots,x_{p_1}}
       \prod_{j=1}^{p_1}N^{(n-1)}_{p_2,\ldots,p_n} E(x_{j-1},x_j)\,,
\end{equation*}
starting with the underlying set in dimension zero. The natural zigzag of~\cite[Theorem~3.16]{AM} compares the Street nerve with the diagonal of this nerve. Iterated Eilenberg--Zilber then gives the normalized total complex. Finally use the normalization projection in the reverse direction in the zigzag. This projection from the unnormalized total complex is a natural quasi-isomorphism by normalization in each direction in turn.

Take the cone of the map for~$F\to E$ at each point of this zigzag. Each comparison gives a quasi-isomorphism of cones by their long exact sequences. At the endpoints the inclusions are degreewise injective, so the cones map quasi-isomorphically to the quotients. We can therefore compute the relative group in the quotient of the two unnormalized total complexes.

If any index is zero, the recursion stops before it can use an~$n$-cell. Such a term vanishes in the quotient. In total degree~$n$ only~$(1,\ldots,1)$ remains, giving the free group on~$n$-cells modulo identity~$n$-cells. In total degree~$n+1$ just one index, say the~$(i+1)$st, is~$2$ and the others are~$1$. This gives a composable pair of~$n$-cells in direction~$i$. The~$i$ preceding indices all equal one, so its boundary is
\begin{equation*}
            (-1)^i\bigl([v]-[u*_i v]+[u]\bigr)\,,
\end{equation*}
where~$u*_i v$ means first~$u$, then~$v$. Faces taken in any other direction have a zero index. A pair of identity~$n$-cells already comes from~$F$ and gives the zero relation. Pairs with just one identity~$n$-cell are retained, so we also get additivity for whiskered cells. These are exactly the defining relations of~$\lambda_n E$, giving a natural isomorphism~$\theta_E:H_n(BE,BF;\Z)\to\lambda_n E$.

It remains to compare~$\theta_E$ with the actual relative map~$\pi_E^{\rm rel}$ on homology. The composite~$T_E=\pi_E^{\rm rel}\theta_E^{-1}$ is a natural endomorphism of~$\lambda_n$ on strict~$n$-categories. Evaluate it on the free globe~$D_n$ with principal~$n$-cell~$\delta_n$. Both~$D_n$ and its boundary~$D_n^{(n-1)}$ are free, and the absolute comparisons for them are quasi-isomorphisms by~\cite[Proposition~5.1.2, Lemma~5.2.1 and Proposition~5.2.3]{G}. The long exact sequences of the pair give an isomorphism on the globe. Thus~$T_{D_n}[\delta_n]=\epsilon_n[\delta_n]$ with~$\epsilon_n=\pm1$. For each~$n$-cell~$u$ of~$E$ let~$f_u:D_n\to E$ classify~$u$. Then
\begin{equation*}
     T_E[u]=(\lambda_n f_u)T_{D_n}[\delta_n]=\epsilon_n[u]\,.
\end{equation*}
The classes~$[u]$ generate~$\lambda_n E$, so~$\pi_E^{\rm rel}=\epsilon_n\theta_E$ is an isomorphism.
\end{proof}

\begin{proposition}\label{prop:low}
For free~$D$, the map~$\pi_D$ induces isomorphisms in degrees~$0$ through~$3$ and a surjection in degree~$4$. If~$D$ is free on a~$2$-polygraph and has no bubbles, the map is a quasi-isomorphism.
\end{proposition}

\begin{proof}
Write~$Q_n=\Cone(\pi_{D^{(n)}})$. The two chain complexes in~\eqref{eq:canonical} are filtered by these skeleta. On abelianizations the inclusion is an isomorphism in the old dimensions. By Lemma~\ref{lem:layer} the relative comparison has target concentrated in degree~$n$ and is an isomorphism through that degree. The relative cone is~$Q_n/Q_{n-1}$. Its long exact sequence gives
\begin{equation}\label{eq:relcone}
              H_j(Q_n/Q_{n-1})=0\qquad (j\le n+1)\,.
\end{equation}

At~$j=n+1$ one uses injectivity of~\eqref{eq:layer} and vanishing of the relative target in degree~$n+1$.

Since~$D$ is free, each~$D^{(n)}$ is free on the generators of dimensions at most~$n$. The comparison on~$D^{(0)}$ is the identity. Taking~$n=1$ in~\eqref{eq:relcone} gives~$H_j(Q_1)=0$ for~$j\le2$. In higher degrees the only possible contribution is the shifted homology of the free path category~$D^{(1)}$. Its normalized nerve complex is exactly the horizontal bar complex of Proposition~\ref{prop:bar} with no~$2$-letters, hence has no homology above degree one. Thus~$Q_1$ is acyclic. Formula~\eqref{eq:relcone} gives vanishing for~$Q_2$ through degree three. The additional degree needed for the induction is
\begin{equation*}
          H_4(Q_2)\cong H_3(BD^{(2)};\Z)=0
\end{equation*}
by Corollary~\ref{prop:higher}, since~$\lambda D^{(2)}$ is concentrated in degrees at most two. For~$n\ge3$, formula~\eqref{eq:relcone} now propagates vanishing through degree four. Every simplex uses only finitely many dimensions, so~$\Cone(\pi_D)$ is the filtered union of the~$Q_n$. Its long exact sequence proves the first assertion. The second follows at once from Corollary~\ref{prop:higher}.
\end{proof}

\subsection{Weak local coefficients}\label{sec:coeff}

For a strict~$\omega$-category~$E$ write~$c_1E$ for the category obtained by identifying the two boundary arrows of every~$2$-cell. A weak local system is a functor~$M:(c_1E)^{\mathrm{op}}\to\mathrm{Ab}$. An arrow acts from its target to its source and need not act invertibly. We recall the conventions of Guetta and Maltsiniotis~\cite[Sections~1, 3, 4 and~6]{GM}.

On the Street side,~$S(E;M)$ has one copy of~$M(x_k)$ for each nondegenerate~$k$-simplex with last vertex~$x_k$. The last face pulls back the coefficient along the last edge. On the polygraphic side, for free~$E$ the complex~$\lambda(E;M)$ has one copy of~$M(y)$ per generator with terminal object~$y$~\cite[Proposition~3.30]{GM}. Write~$\langle v\rangle$ for the class in~$c_1E$ of an arrow~$v$, or of either~$1$-boundary if~$v$ has higher dimension. In traversal order the composition relations are
\begin{equation}\label{eq:coeffrule}
 [u*_i v,m]=
 \begin{cases}
    [u,M(\langle v\rangle)m]+[v,m] & i=0\,,\\
    [u,m]+[v,m] & i>0\,.
 \end{cases}
\end{equation}
The differential is target minus source, with pullback along the edge for the source in degree one. For free~$E$, the comparison is represented by the chain map~$\pi_{E,M}$ taking the principal cell with the given last-vertex coefficient~\cite[Sections~3.22--3.23, 3.26, 4.6--4.8 and~6]{GM}. In general the target of the derived comparison is computed on a free resolution.

\begin{proof}[Proof of Theorem~\ref{cor:omega}]
Let~$D$ be free and let~$f:D\to A$ be any functor to an ordinary small category. We first prove the assertions with coefficients pulled back from~$A$. For~$b\in A$ take the representable abelian presheaf~$M_b=\Z A(-,b)$ and form
\begin{equation*}
            D_b=D\times_A(A/b)\,.
\end{equation*}
An object over~$y$ is labelled by an arrow~$h:f(y)\to b$. Each cell with terminal object~$y$ lifts uniquely after this label is chosen. For~$u*_0v$ the intermediate label is~$f(\langle v\rangle)h$ in traversal order, where we also write~$f$ for the induced functor~$c_1D\to A$. For~$u*_i v$ with~$i>0$, both factors have terminal label~$h$. Thus identities and factorizations lift uniquely. The projection is a discrete Conduch\'e functor, so~$D_b$ is free with precisely the lifted generators by~\cite[Theorem~1.6.18 and paragraph~1.6.19]{G}. If~$D$ is a bubble-free~$2$-category, so is~$D_b$. Projection preserves the number of generating steps of a~$2$-cell.

A simplex likewise lifts uniquely from a label at its last vertex, by pulling back along the edges to that vertex. The triangular relations ensure compatibility, and a degeneracy downstairs lifts to the corresponding degeneracy. Reading the basis labels gives a commutative square of chain complexes
\begin{equation}\label{eq:labels}
 \begin{array}{ccc}
 S(D;f^*M_b)&\xrightarrow{\ \pi_{D,f^*M_b}\ }&\lambda(D;f^*M_b)\\
 \big\downarrow\rlap{\scriptsize$\ \cong$} && \big\downarrow\rlap{\scriptsize$\ \cong$}\\
 S(D_b)&\xrightarrow{\ \pi_{D_b}\ }&\lambda D_b\,.
 \end{array}
\end{equation}
Indeed, the left vertical map sends a simplex with a basis label to its unique lift, with the last face precomposing that label. On the right, lifting a composite distributes the labels among its generating occurrences exactly as in~\eqref{eq:coeffrule}. Both routes therefore give the class of the same lifted principal cell. Proposition~\ref{prop:low} applies to the bottom row.

Resolve any abelian presheaf on~$A$ by sums of the~$M_b$. Such a resolution is obtained by taking a representable for each element at each object and repeating on the kernel. In each chain degree both functors in the top row of~\eqref{eq:labels} are direct sums of evaluations, hence exact and compatible with sums. Apply their comparison cone to the resolution. Taking homology first in the resolution direction recovers the cone for the given presheaf. In the other direction the groups vanish through degree four, or in all degrees in the bubble-free case. The first-quadrant total complex therefore gives the same vanishing for the given coefficients.

For general~$E$ take a polygraphic resolution~$p:D\to E$, a folk trivial fibration with~$D$ free. A weak equivalence of nerves alone would not suffice for the passage to weak coefficients. For instance, the inclusion of the terminal vertex in~$[1]$ induces~$\Z\to0$ on~$H_0$ for the presheaf with~$M(1)=\Z$ and~$M(0)=0$.

Set~$A=c_1E$ and use the composite~$D\to E\to A$. We claim that the map
\begin{equation*}
                   S(D;p^*M)\longrightarrow S(E;M)
\end{equation*}
is a quasi-isomorphism. Indeed, set~$E_b=E\times_A(A/b)$. The labelling of simplices works for~$E$ without freeness. For~$M_b$ the map is thus induced by~$D_b\to E_b$, a pullback of~$p$ and hence a folk trivial fibration. Its Street nerve is a weak equivalence~\cite[Lemma~3.6.1]{G}. Resolving~$M$ as above proves the claim.

On the polygraphic side,~$H^{\pol}(p,M)$ is invertible by~\cite[Theorem~3.24]{GM}. Write~$\kappa$ for the comparison in the derived category. Naturality of the counit gives
\begin{equation*}
       \kappa_{E,M}\,S(p)=H^{\pol}(p,M)\,\kappa_{D,p^*M}\,.
\end{equation*}
Both~$D$ and the Street categorification~$c\St D$ are free. The counit~$c\St D\to D$ therefore represents~$\kappa_{D,p^*M}$ after applying chains with coefficients, giving precisely~$\pi_{D,p^*M}$ under the identification of~\cite[Proposition~4.7 and Theorem~4.8]{GM}. Both maps induced by~$p$ are invertible in the derived category. Hence~$\kappa_{E,M}$ has the asserted range of isomorphisms and surjectivity. For free bubble-free~$2$-categories the preceding calculation with presheaves already gives the result in all degrees.
\end{proof}

\section{The presentation complex and the bubble obstruction}\label{sec:space}

The two-dimensional presentation complex captures the first two homotopy groups even when there are bubbles. To locate the first possible discrepancy we compare universal covers. A bubble then gives a class in degree four that cannot come from a sphere.

\subsection{The cellular map}

Let~$X_P$ have one vertex per object, one oriented edge per~$1$-generator and a disk for each~$a\in P_2$. The attaching loop follows~$t(a)$ and returns along~$s(a)$ in reverse. In~$\St C$ a triangle with consecutive sides~$u,v$ and long side~$w$ carries a cell~$\alpha:w\arr uv$. Its oriented boundary is~$[v]-[w]+[u]$. Denote the composition triangle by~$B(u,v)$, with long side~$uv$ and identity cell. Let~$V(a)$ have consecutive sides~$t(a),1$ and long side~$s(a)$, with cell~$a$.

Send vertices and generating edges to their namesakes in~$BC$. The path spelling of~$w$ in generating edges is homotopic relative to endpoints to the single edge~$[w]$. Use the fan of composition triangles
\begin{equation*}
       F(1)=F(e)=0,\qquad F(we)=F(w)+B(w,e)
\end{equation*}
for a generating edge~$e$, with the constant homotopy at an empty path. On the disk of~$a$ pass from the spelling of~$s(a)$ to its single edge, across~$V(a)$ and then to the spelling of~$t(a)$. This defines a cellular map~$j_P:X_P\to BC$. With the indicated orientations its cellular chain map satisfies
\begin{equation}\label{eq:fansection}
     (j_P)_\#(a)=V(a)+F(t(a))-F(s(a)),\qquad
     \pi_C (j_P)_\#=\id_{L(P)}\,.
\end{equation}
The fan has boundary equal to the sum of the generating edges minus~$[w]$. Thus the first formula has boundary~$[t(a)]_{\rm let}-[s(a)]_{\rm let}$. The second follows since the composition triangles have identity top cells. When both paths are empty, only~$V(a)$ remains.

\begin{proposition}\label{prop:connected}
The map~$j_P$ is~$3$-connected for every~$P$. If~$C$ is bubble-free, it is a homotopy equivalence.
\end{proposition}

\begin{proof}
On the vertices, the fundamental groupoid of~$BC$ has a generator for each nonempty path and the relations~$w=uv$ given by the triangles. An empty path represents an identity by degeneracy. Composition triangles eliminate composite arrows. The remaining relations follow from~$s(a)=t(a)$ for the generators, since each~$2$-cell is assembled by composition and whiskering. Conversely,~$V(a)$ gives each such relation. This is precisely the groupoid~$\Pi$ presented by~$X_P$, and~$j_P$ induces the identification, including components.

Fix a component and a vertex~$b$ in it. Use the coefficient system~$M(y)=\Z\Pi(y,b)$, acting by precomposition. Its basis records a path class from the terminal vertex to~$b$. A characteristic cell lifts uniquely to the universal cover after one specifies this class at its terminal vertex. For clarity, let~$h:y\to b$ be the terminal label of a lifted path~$w=e_1\cdots e_k$ ending at~$y$. The lifted edge sum is
\begin{equation}\label{eq:tails}
       [w;h]_{\rm let}=\sum_{j=1}^{k}
       \bigl(e_j,\,[e_{j+1}\cdots e_k]h\bigr)\,,
\end{equation}
where brackets on the right denote classes in~$\Pi$. The empty suffix acts as the identity. The source and target of~$a$ give the same initial label, and the lifted disk has boundary~$[t(a);h]_{\rm let}-[s(a);h]_{\rm let}$. Indeed,~\eqref{eq:tails} is~\eqref{eq:coeffrule} iterated along a path. For a lifted simplex only the last face can change the terminal label. We thus identify the cellular chains of the two universal covers with~$\lambda(C;M)$ and~$S(C;M)$, respectively. Choose the lift of~$j_P$ preserving the identity label at~$b$. The lifted composition triangles still have identity top cells, and the lifted~$V(a)$ retains the label~$h$. Thus~\eqref{eq:fansection} gives
\begin{equation*}
         \pi_{C,M}\,(\widetilde j_P)_\#=\id_{\lambda(C;M)}\,.
\end{equation*}
By Theorem~\ref{cor:omega}, the lift induces a homology isomorphism through degree three, and in all degrees if~$C$ is bubble-free.

The mapping cylinder pair of the lift is~$1$-connected, with both spaces simply connected. Its relative homology vanishes through degree three. Relative Hurewicz, applied successively in degrees two and three, gives the same vanishing for relative homotopy~\cite[Theorem~4.32]{H}. In the bubble-free case the lift is a homotopy equivalence by the homological Whitehead theorem~\cite[Corollary~4.33]{H}. Coverings preserve the higher homotopy groups. Combining this with the groupoid computation gives the stated connectivity and, in the second case, a homotopy equivalence by Whitehead's theorem.
\end{proof}

\subsection{Independent bubbles}

For a bubble~$\alpha$ let~$c(\alpha)\in\Z P_2$ count its generating occurrences. This vector is nonzero and lies in the kernel of~$d_2$. For a vertex~$x$ write~$B_x C$ and~$X_{P,x}$ for the corresponding components.

\begin{theorem}\label{thm:bubbles}
Suppose that~$\alpha_1,\ldots,\alpha_s$ are bubbles at the same object~$x$, with~$s\ge1$ and their count vectors linearly independent over~$\Q$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For each~$r\ge1$, the group~$H_{2r}(B_x C;\Z)$ has a free abelian direct summand of rank~$\binom{r+s-1}{r}$. The integral cohomology ring contains a polynomial subring on~$s$ classes of degree two.
\item The kernel of~$(j_P)_*:\pi_3(X_{P,x},x)\to\pi_3(B_x C,x)$ has a free abelian direct summand of rank~$\binom{s+1}{2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let~$M_s=B^2(\N^s)$ have one object, one arrow and~$\N^s$ as its monoid of~$2$-cells, with both compositions given by addition. Here~$\N$ includes zero. The coordinatewise order on~$\Z^s$ is directed, since any two vectors have a coordinatewise maximum. Its positive cone is~$\N^s$. Ara's theorem~\cite[Theorem~4.9 and Example~4.10]{A} therefore gives
\begin{equation*}
             Y:=BM_s\simeq K(\Z^s,2)\simeq(\mathbb{CP}^{\infty})^s\,.
\end{equation*}
The two compositions on the endomorphisms of~$1_x$ coincide and are commutative by interchange. Thus sending the standard generators to the bubbles defines a strict functor~$i:M_s\to C$. Choose~$s$ coordinates on~$\Z P_2$ giving a nonsingular minor of the count vectors. Sending the corresponding generators to the standard basis of~$\N^s$ and all others to zero defines a strict functor~$p:C\to M_s$.

Write~$I:Y\to B_x C$ and~$P':B_x C\to Y$ for the resulting maps. The category~$M_s$ is free on~$s$ bubble generators by the same interchange argument. By naturality of the degree-two comparison,~$(P'I)_*$ on~$H_2(Y;\Z)$ is the chosen count matrix, with vectors as columns. It is invertible over~$\Q$. Since~$H^*(Y;\Z)=\Z[u_1,\ldots,u_s]$ with~$|u_i|=2$, the composite is a rational homology and cohomology isomorphism in every degree. In particular~$(P')^*$ is injective integrally, since its source has no torsion. The image of~$P'_*$ on~$H_{2r}$ has full rank in the free abelian group~$H_{2r}(Y;\Z)$, whose basis is dual to the degree-$r$ monomials. This image is free abelian, so the surjection onto it splits. The image of~$I_*$ itself need not be a direct summand. For example, take~$C=M_1$ and choose twice the generating bubble. Then~$I_*$ acts by~$2$ on~$H_2$ and by~$4$ on~$H_4$.

For~\textup{(ii)} let~$U$ and~$V$ be the universal covers of~$B_x C$ and~$X_{P,x}$, respectively. Use the mapping cylinder of the lifted map to interpret the pair~$(U,V)$. By Proposition~\ref{prop:connected} the pair is~$3$-connected. As~$V$ is simply connected, the relative Hurewicz map in degree four is an isomorphism~\cite[Theorem~4.32]{H}. Since~$V$ is two-dimensional,~$H_4(U)\to H_4(U,V)$ is an isomorphism as well. In the exact sequence
\begin{equation*}
    \pi_4(U)\longrightarrow\pi_4(U,V)
    \xrightarrow{\partial}\pi_3(V)\longrightarrow\pi_3(U)
\end{equation*}
the first arrow therefore identifies with the absolute Hurewicz map into~$H_4(U)$ by naturality. Passing back to the base spaces in degree three gives
\begin{equation}\label{eq:hopf}
       \ker\bigl(\pi_3(j_P,x)\bigr)
       \cong H_4(U;\Z)\big/\operatorname{im}
       \bigl(\pi_4(U)\xrightarrow{\ h\ } H_4(U;\Z)\bigr)\,.
\end{equation}
Lift~$I$ to~$U$ using simple connectivity of~$Y$. The composite~$U\to B_x C\xrightarrow{P'}Y$ kills the spherical classes in~$H_4(U)$ because~$\pi_4(Y)=0$. Its map on the quotient in~\eqref{eq:hopf} still has full rank in~$H_4(Y)$, as witnessed by the lift of~$I$. Splitting the surjection onto that image proves~\textup{(ii)}.
\end{proof}

\newpage
\paragraph{A Hopf class.}
For~$s=1$ let~$z$ generate~$\pi_2(Y)$ and take the unique~$v\in\pi_2(X_{P,x},x)$ satisfying~$(j_P)_*v=I_*z$. For the Hopf map~$\eta:S^3\to S^2$ we have~$(j_P)_*(v\eta)=I_*(z\eta)=0$ because~$\pi_3(Y)=0$. The class~$v\eta$ has infinite order. Indeed, collapse the~$1$-skeleton and project onto the sphere of a generator occurring~$m>0$ times in the bubble. By~\eqref{eq:fansection} and naturality of the comparison and Hurewicz,~$h(v)=(\pi_C)_*I_*h(z)=\pm c(\alpha_1)$. Thus the image of~$v$ has degree~$\pm m$, and~$v\eta$ maps to~$m^2\eta$ by the Hopf invariant~\cite[Section~4.B, Exercise~1]{H}.

Both bounds are attained for~$M_s$ with its~$s$ standard generating bubbles. Its presentation complex is~$\bigvee_s S^2$, and~\eqref{eq:hopf} identifies the entire kernel with~$H_4(Y;\Z)$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the absence of bubbles the comparison is a quasi-isomorphism by Proposition~\ref{prop:low}, and~$j_P$ is a homotopy equivalence by Proposition~\ref{prop:connected}. Either conclusion forces~$H_4(BC;\Q)=0$ by dimension. If there is a bubble, Theorem~\ref{thm:bubbles} with~$s=1$ gives nonzero rational fourth homology and a nonzero kernel on~$\pi_3$. This proves all the equivalences.
\end{proof}


\begin{thebibliography}{Gue21}
\bibitem[Ara19]{A}
D.~Ara. A Quillen Theorem B for strict~$\infty$-categories.
\emph{J. Lond. Math. Soc.} (2) \textbf{100} (2019), 470--497.
\doi{10.1112/jlms.12220}.

\bibitem[AM22]{AM}
D.~Ara and G.~Maltsiniotis. Comparaison des nerfs~$n$-cat\'egoriques.
\emph{Algebr. Geom. Topol.} \textbf{22} (2022), 2867--2914.
\doi{10.2140/agt.2022.22.2867}.

\bibitem[DV22]{DV}
A.~Delpeuch and J.~Vicary. Normalization for planar string diagrams and a quadratic equivalence algorithm.
\emph{Log. Methods Comput. Sci.} \textbf{18} (2022), no.~1, 10:1--10:38.
\doi{10.46298/lmcs-18(1:10)2022}.

\bibitem[GS06]{GS}
V.~S.~Guba and M.~V.~Sapir. Diagram groups and directed~$2$-complexes: homotopy and homology.
\emph{J. Pure Appl. Algebra} \textbf{205} (2006), 1--47.
\doi{10.1016/j.jpaa.2005.06.012}.
Numbering as in \href{https://arxiv.org/abs/math/0301225v2}{arXiv:math/0301225v2}.

\bibitem[Gue21]{G}
L.~Guetta. \emph{Homology of strict~$\omega$-categories}.
Ph.D. thesis, Universit\'e de Paris, 2021.
\href{https://arxiv.org/abs/2104.12662v1}{arXiv:2104.12662v1}.

\bibitem[GM24]{GM}
L.~Guetta and G.~Maltsiniotis. Homologie polygraphique des syst\`emes locaux.
\emph{Adv. Math.} \textbf{448} (2024), 109719.
\doi{10.1016/j.aim.2024.109719}.

\bibitem[Hat02]{H}
A.~Hatcher. \emph{Algebraic Topology}.
Cambridge University Press, 2002.
\href{https://pi.math.cornell.edu/~hatcher/AT/ATpage.html}{Author's online edition}.

\bibitem[Jam55]{J}
I.~M.~James. Reduced product spaces.
\emph{Ann. of Math.} (2) \textbf{62} (1955), 170--197.
\doi{10.2307/2007107}.

\bibitem[Wei94]{W}
C.~A.~Weibel. \emph{An Introduction to Homological Algebra}.
Cambridge Studies in Advanced Mathematics~38, Cambridge University Press, 1994.
\end{thebibliography}
\end{document}